\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Illuminating Convex Bodies with O(d 2\string^d) Directions}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert #1\rVert_G}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\,\mathrm{d}}
\DeclareMathOperator{\conv}{conv}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\firstcite}[1]{\hypertarget{first.#1}{}\cite{#1}}
\newcommand{\returnkey}{Levi}
\newcommand{\entry}[1]{\renewcommand{\returnkey}{#1}\bibitem{#1}}
\makeatletter
\renewcommand{\@biblabel}[1]{\hyperlink{first.\returnkey}{\textcolor{black}{[#1]}}}
\makeatother

\title{Illuminating Convex Bodies with $O(d\,2^d)$ Directions}
\author{Samuel Korsky}
\makeatletter
\date{\ifx\@author\@empty\vspace{-1.7em}\fi December 25, 2026}
\makeatother

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent We prove that every convex body in $\R^d$ can be illuminated by $O(d\,2^d)$ directions, improving upon a bound of Gorodzha by a factor of $\log d$. For every fixed $\kappa>0$ and all sufficiently large $d$, we cover any convex body $K\subset\R^d$ by $O_\kappa(d\,2^d)$ translates of $(1-\kappa/d)K$.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Let $K\subset\R^d$ be a convex body, that is, a compact convex set with nonempty interior. A nonzero vector $u$ \emph{illuminates} a point $x\in\partial K$ if $x+tu\in\operatorname{int}K$ for some $t>0$. Write $I(K)$ for the least number of directions needed to illuminate every point of $\partial K$, and let $I_d$ be the largest illumination number of a convex body in $\R^d$.

\begin{theorem}\label{thm:main}
There is an absolute constant $C>0$ such that $I_d\le Cd\,2^d$ for all $d\ge1$.
\end{theorem}

At a vertex of the cube $[0,1]^d$, the sign of each coordinate of an illuminating direction is prescribed by the corresponding coordinate of the vertex. Thus no direction illuminates two vertices. The $2^d$ vectors in $\{-1,1\}^d$ illuminate the cube, so $I_d\ge2^d$. Hadwiger's conjecture asserts that $I_d=2^d$.

The problem was originally posed in terms of coverings. In 1955, Levi~\firstcite{Levi} showed that three translates of the interior of a plane convex body suffice to cover it unless it is a parallelogram, in which case four are necessary and sufficient. Hadwiger~\firstcite{Had} posed the general covering problem in 1957. Gohberg and Markus~\firstcite{GM} independently conjectured that every convex body in $\R^d$ can be covered by $2^d$ smaller positive homothets of itself.

For sets $A,B\subset\R^d$, write $N(A,B)$ for the least number of translates of $B$ needed to cover $A$. Boltyanski~\firstcite{Bol} proved that
\[
 I(K)=\min_{0<\lambda<1}N(K,\lambda K).
\]
Indeed, translate $K$ so that $0\in\operatorname{int}K$. If $x\in\partial K$ lies in $v+\lambda K$ with $0<\lambda<1$, then $x-v\in\lambda K\subset\operatorname{int}K$. Thus $-v$ illuminates every boundary point covered by this translate.

Conversely, suppose $u_1,\ldots,u_m$ illuminate $\partial K$. The open sets $\operatorname{int}K-tu_i$ with $t>0$ cover $K$. Choose a finite subcover and let $s$ be the least value of $t$ used. If $x\in K$ and $x+tu_i\in\operatorname{int}K$ for some $t\ge s$, then $x+su_i\in\operatorname{int}K$ by convexity. Thus the $m$ sets $\operatorname{int}K-su_i$ cover $K$. By compactness we may replace $\operatorname{int}K$ by $\lambda K$ for some common $\lambda<1$.

In dimension three, Aiger, Har-Peled and \v{Z}u\v{z}i\'c~\firstcite{AHP} recently gave a proof that $I_3=8$.

Combining Rogers' covering theorem~\firstcite{Rog} with the Rogers--Shephard inequality~\firstcite{RS} gives the classical bound of Rogers and Zong~\firstcite{RZ} for $d\ge3$,
\[
 I_d\le\binom{2d}{d}(d\log d+d\log\log d+5d)=O(4^d\sqrt d\log d).
\]
The binomial coefficient bounds $|K-K|/|K|$, where $|\cdot|$ denotes volume. For a centrally symmetric body this ratio is $2^d$. For a simplex it is $\binom{2d}{d}$, although $d+1$ smaller positive homothets suffice. Indeed, each point of the simplex has a barycentric coordinate at least $1/(d+1)$ and hence belongs to the copy of ratio $d/(d+1)$ centred at the corresponding vertex.

Huang, Slomka, Tkocz and Vritsiou~\firstcite{HSTV} used thin-shell estimates to prove that $I_d\le 4^d\exp(-c\sqrt d)$ for some absolute $c>0$ and all sufficiently large $d$. Campos, van Hintum, Morris and Tiba~\firstcite{CHMT} obtained an upper bound in terms of the isotropic constant. Together with the solution of Bourgain's slicing problem by Klartag and Lehec~\firstcite{KL}, their bound gives $I_d\le(4-\varepsilon)^d$ for some absolute $\varepsilon>0$ and all sufficiently large $d$.

Nasz\'odi~\firstcite{Nas} introduced fractional illumination. Assign nonnegative weights to finitely many directions so that at each boundary point the directions illuminating it have total weight at least one. The fractional illumination number is the infimum of the sum of the weights. Nasz\'odi bounded it by $2^d$ for centrally symmetric bodies and conjectured this bound in general.

Gorodzha~\firstcite{Gor} proved Nasz\'odi's conjecture, with equality precisely for parallelotopes. Using an overlap estimate and a greedy covering of a finite net, he also proved that
\[
 I_d\le 2^d(d\log d+d\log\log d+O(d)).
\]
This determines the exponential rate of $I_d$. Theorem~\ref{thm:main} removes the logarithmic factor, leaving a factor of order $d$ between the upper bound and the example of the cube. We prove the following estimate for coverings of a prescribed ratio.

\begin{theorem}\label{thm:cover}
There is an absolute constant $C>0$ such that for every convex body $K\subset\R^d$ and every $0<b<1$,
\[
 N\!\left(K,\frac{1+2b}{3}K\right)\le Cd\left(1+\frac1b\right)^d.
\]
\end{theorem}

Letting $b$ tend to one gives Theorem~\ref{thm:main}. For fixed $\kappa>0$ and $d>3\kappa/2$, taking $b=1-3\kappa/(2d)$ gives $N(K,(1-\kappa/d)K)\ll_\kappa d\,2^d$ as $d\to\infty$, since $1+1/b=2+O_\kappa(1/d)$.

If one can cover a proportion $p$ of any subset of $M$ points by one translate, a greedy covering uses at most $(1+\log M)/p$ translates. Gorodzha~\cite{Gor} takes a net of size $M\le(4d\log d+2)^d$ and obtains $p\asymp 2^{-d}$. The factor $d\log d$ comes from $\log M$.

We cover $K$ by sets each having a segment of possible representatives. Covering any one representative suffices to cover the whole set after a change of centre and ratio. Longer segments allow us to cover a larger proportion of the sets at once (Lemma~\ref{lem:hit}). We construct the segments in Lemma~\ref{lem:group}, using Lemma~\ref{lem:pack} to bound the number of sets at each scale.

\section{Covering a family of sets}
\label{sec:segments}

Fix a convex body $K\subset\R^d$ and $0<b<1$. Put
\[
 B=bK,\qquad \beta=\frac{1+2b}{3},\qquad D=\frac{|K+B|}{|B|}=\left(1+\frac1b\right)^d.
\]
For $A\subset K$, call $z\in\R^d$ a \emph{representative} of $A$ if $3y-2z\in K$ for every $y\in A$. If $z\in u+B$, then for every $y\in A$ we have
\[
 y=\tfrac13(3y-2z)+\tfrac23 z\in\tfrac23 u+\tfrac13(K+2B)=\tfrac23 u+\beta K.
\]
In particular, if $u+B$ contains a representative of each of several sets, the same translate of $\beta K$ covers all of them.

To measure the lengths of segments of representatives, put
\[
 g(z)=\frac{|B\cap(B+z)|}{|B|},\qquad G=\{z\in\R^d:g(z)\ge1/2\}.
\]
The function $g$ is continuous and even, with $g(0)=1$. By the Brunn--Minkowski inequality, $g^{1/d}$ is concave on $B-B$. Indeed, a convex combination of two intersections is contained in the intersection corresponding to the same convex combination of the two shifts. Thus $g$ is log-concave and $G$ is an origin-symmetric convex body. Write $\norm z$ for the norm with unit ball $G$.

If $\norm z=r\ge1$, then $g(z/r)=1/2$ by continuity. Log-concavity gives $g(z/r)\ge g(z)^{1/r}$, so $g(z)\le 2^{-r}$. In particular,
\begin{equation}\label{eq:decay}
 g(z)\le 2^{1-\norm z}\qquad(z\in\R^d).
\end{equation}

\begin{lemma}\label{lem:hit}
Let $\ell\ge0$ and let $A_1,\ldots,A_n\subset K$. Suppose that each $A_i$ has a segment of representatives in $K+G$ of length at least $\ell$ in the norm $\norm{\cdot}$. Then some translate of $\beta K$ covers at least $cn(1+\ell)/D$ of the sets for an absolute constant $c>0$. We allow a segment to be a single point.
\end{lemma}

\begin{proof}
Write the $i$th segment as $z_i(t)=a_i+tv_i$ for $0\le t\le1$, where $\norm{v_i}\ge\ell$. For $u\in\R^d$ put
\[
 f_i^\pm(u)=\int_0^1\mathbf 1_{z_i(t)\,\pm\,B}(u)\dd t,\qquad F^\pm(u)=\sum_{i=1}^n f_i^\pm(u).
\]
If $f_i^-(u)>0$, then $u+B$ meets the $i$th segment, so $\tfrac23u+\beta K$ covers $A_i$. We wish to find a point $u$ at which many of the $f_i^-$ are positive.

We use the overlap identity in Gorodzha's argument~\cite{Gor}. For any $z,z'\in\R^d$, reflection in their midpoint takes $(z+B)\cap(z'+B)$ to $(z-B)\cap(z'-B)$. Expanding the squares and integrating gives $\int(F^-)^2=\int(F^+)^2$, where integrals without a specified domain are over $\R^d$.

For $z\in K+G$, write $z=k+w$ with $k\in K$ and $w\in G$. The intersection of $z+B$ with $k+B\subset K+B$ has volume $|B|g(w)\ge |B|/2$. Thus $\int_{K+B}F^+\ge n|B|/2$, and Cauchy--Schwarz gives
\begin{equation}\label{eq:lower}
 \int(F^-)^2=\int(F^+)^2\ge\frac{1}{|K+B|}\left(\int_{K+B}F^+\right)^2\ge\frac{n^2|B|}{4D}.
\end{equation}

For a fixed $i$, the intersection of $z_i(s)-B$ and $z_i(t)-B$ has volume $|B|g((s-t)v_i)$. For independent uniform $s,t\in[0,1]$, the difference $r=|s-t|$ has density $2(1-r)$. Thus by~\eqref{eq:decay},
\[
 \int(f_i^-)^2=2|B|\int_0^1(1-r)g(rv_i)\dd r
 \le 2|B|\int_0^1 2^{1-r\ell}\dd r\ll\frac{|B|}{1+\ell}.
\]
Let $m$ be the largest number of the $f_i^-$ which are positive at a common point. Applying Cauchy--Schwarz at each $u$ to the at most $m$ nonzero terms gives
\[
 \int(F^-)^2\le m\sum_{i=1}^n\int(f_i^-)^2\ll\frac{mn|B|}{1+\ell}.
\]
Comparing this with~\eqref{eq:lower} gives $m\gg n(1+\ell)/D$, as required.
\end{proof}

\section{A packing estimate}
\label{sec:packing}

For $x\in K$ put
\[
 r(x)=\max\{\norm v:x+v,x-v\in K+G\}.
\]
We have $r(x)\ge1$ since $x+G\subset K+G$. In the next section we use a segment through $x$ of length $2r(x)$ to construct segments of representatives for sets near $x$. We first bound the number of well-separated points $x$ for which $r(x)$ is small.

\begin{lemma}\label{lem:cap}
Let $A\subset\R^d$ be a convex body. There is a point $a\in A$ such that $|A\cap(2a-A)|\ge2^{-d}|A|$. If $0\in\operatorname{int}A$, there is a vector $q$ with $\max_{z\in A}\ip qz=1$ such that for every $t\ge0$,
\[
 |\{z\in A:\ip qz\ge-t\}|\le (2+2t)^d|A\cap(-A)|.
\]
\end{lemma}

\begin{proof}
Write $s_A(a)=|A\cap(2a-A)|$ for the unnormalised symmetry function of Stein~\firstcite{Stein}. Since the midpoint of any two points of $A$ lies in $A$, we have $s_A(a)=0$ for $a\notin A$. Substituting $w=2a$ and applying Fubini's theorem gives
\[
 \int_A s_A(a)\dd a=2^{-d}\int_{\R^d}|A\cap(w-A)|\dd w=2^{-d}|A|^2,
\]
which proves the first assertion.

Suppose $0\in\operatorname{int}A$. The function $s_A$ is continuous and, as in Section~\ref{sec:segments}, $s_A^{1/d}$ is concave on $A$ by the Brunn--Minkowski inequality. Thus $\{a:s_A(a)>s_A(0)\}$ is an open convex set missing the origin. Separating it from the origin gives a nonzero vector $q$ such that $s_A(a)\le s_A(0)$ whenever $\ip qa\ge0$. If the set is empty, any nonzero $q$ will do.

Normalise $q$ so that $\max_{z\in A}\ip qz=1$ and put $P=\{z\in A:\ip qz\ge0\}$. Applying the first assertion to $P$ gives
\[
 2^{-d}|P|\le\max_{a\in P}s_P(a)\le\max_{a\in P}s_A(a)\le s_A(0).
\]
Choose $z_*\in A$ with $\ip q{z_*}=1$. For each $t\ge0$, the map $z\mapsto(z+tz_*)/(1+t)$ takes $\{z\in A:\ip qz\ge-t\}$ into $P$. This proves the second assertion.
\end{proof}

\begin{lemma}\label{lem:pack}
Let $R\ge1$ and let $X\subset K$ satisfy $r(x)<2R$ for all $x\in X$ and $\norm{x-y}>1/4$ for distinct $x,y\in X$. Then $\#X\le(CR^2)^d$ for an absolute constant $C$.
\end{lemma}

\begin{proof}
The set $X$ is finite by compactness. For a convex body $A$ containing the origin in its interior, write $A^\circ=\{u:\ip uz\le1\text{ for all }z\in A\}$ for its polar. We assign to each $x\in X$ a subset of $G^\circ$ of large volume and bound the number of these subsets containing any given point.

For $x\in X$ put $A_x=K+G-x$ and $Q_x=A_x^\circ$. Since $G\subset A_x$, we have $Q_x\subset G^\circ$. The assumption $r(x)<2R$ gives $A_x\cap(-A_x)\subset 2RG$. Taking polars gives
\[
 (2R)^{-1}G^\circ\subset\conv(Q_x\cup(-Q_x))\subset Q_x-Q_x.
\]
Indeed, the polar of the convex hull is $A_x\cap(-A_x)$, and $0\in Q_x$.

It follows that $|Q_x|\ge(8R)^{-d}|G^\circ|$ by the bound $|Q-Q|\le4^d|Q|$ of Rogers and Shephard~\cite{RS}. To see this last bound directly, write $w\in(Q-Q)/2$ as $(a_1-a_2)/2$ with $a_1,a_2\in Q$. Then $Q\cap(w+Q)$ contains $(a_1+Q)/2$. Integrating gives
\[
 |Q|^2=\int_{\R^d}|Q\cap(w+Q)|\dd w\ge4^{-d}|Q-Q|\,|Q|.
\]

Apply Lemma~\ref{lem:cap} to $A_x$ and let $q_x$ be the resulting vector. Since $q_x\in Q_x$, the set
\[
 U_x=\tfrac12(q_x+Q_x)
\]
lies in $Q_x$ and has volume at least $(16R)^{-d}|G^\circ|$.

Fix $u\in U_x$ and write $2u=q_x+p$ with $p\in Q_x$. If $u\in U_y$ and $z=y+w$ with $w\in G/8$, then $z-x\in A_x$ and $x-z=(x-w)-y\in A_y$. Since $u\in Q_y$ and $p\in Q_x$,
\[
 \ip{q_x}{z-x}=2\ip u{z-x}-\ip p{z-x}\ge-2-1=-3.
\]
Thus all the sets $y+G/8$ with $u\in U_y$ lie in the same cap of $K+G$. They are pairwise disjoint by the separation assumption. By Lemma~\ref{lem:cap} with $t=3$, the cap has volume at most
\[
 8^d|A_x\cap(-A_x)|\le(16R)^d|G|.
\]
Dividing by $|G/8|$ shows that $u$ belongs to at most $(128R)^d$ of the sets $U_y$. Integrating over $G^\circ$ gives
\[
 (\#X)(16R)^{-d}|G^\circ|\le\sum_{x\in X}|U_x|\le (128R)^d|G^\circ|.\qedhere
\]
\end{proof}

\section{Proof of the covering bound}
\label{sec:proof}

For $R\ge1$ put $E_R=\{x\in K:R\le r(x)<2R\}$. We shall cover $E_R$ by sets to which Lemma~\ref{lem:hit} applies. The two halves of a segment through a point of $E_R$ will play different roles. One keeps the representatives in $K+G$, while the other ensures that they represent every point of the set.

\begin{lemma}\label{lem:group}
For an absolute constant $C$, the set $E_R$ can be covered by at most $(CR^2)^d$ subsets of $K$, each having a segment of representatives in $K+G$ of length at least $(R-1)/4$ in the norm $\norm{\cdot}$.
\end{lemma}

\begin{proof}
Choose a maximal set $X\subset E_R$ with $\norm{x-y}>1/4$ for distinct $x,y\in X$. By maximality, the sets $P_x=K\cap(x+G/4)$ with $x\in X$ cover $E_R$. By Lemma~\ref{lem:pack} we have $\#X\le(CR^2)^d$.

Fix $x\in X$ and write $P=P_x$. Since $x\in K$ and $x+G/4$ is a neighbourhood of $x$, the set $P$ has nonempty interior. We first cover $P$ by at most $26^d$ translates of $P/6$. For this purpose translate $P$ so that $S=P\cap(-P)$ has volume at least $2^{-d}|P|$, as in Lemma~\ref{lem:cap}. A maximal family of disjoint translates of $S/12$ with centres in $P$ lies in $(13/12)P$, so it has at most $13^d|P|/|S|\le26^d$ members. By maximality, the translates of $(S-S)/12=S/6$ with the same centres cover $P$. Since $S\subset P$, this gives the desired covering.

Returning to the original coordinates, let $A=P\cap(a+P/6)$ be nonempty. Write each $y\in A$ as $a+p/6$ with $p\in P$. Choose $z_0$ so that $2z_0=3a-x/2$. Then
\[
 3y-2z_0=\frac{p+x}{2},\qquad
 \norm{z_0-x}\le\tfrac32\norm{y-x}+\tfrac14\norm{p-x}\le\tfrac7{16}.
\]
Thus $z_0$ represents $A$. For each $y\in A$ the point $3y-2z_0$ is the midpoint of $p$ and $x$. Moving the common endpoint $x$ along a segment in $K$ gives a segment of representatives for all of $A$.

Since $x\in E_R$, we can choose $v$ with $\norm v\ge R$ and $x\pm v\in K+G$. Write $x-v=k+w$ with $k\in K$ and $w\in G$. Setting $v'=v+w$ gives
\[
 x-v'=k\in K,\qquad x+v'\in K+2G,\qquad \norm{v'}\ge R-1.
\]
For $0\le t\le1$ put $z_t=z_0+tv'/4$. Since $x-tv'\in K$, we have
\[
 3y-2z_t=\frac{p+x-tv'}{2}\in K
\]
for every $y\in A$. Since $x\in K$ and $x+v'\in K+2G$, we have $x+tv'/4\in K+G/2$ by convexity. Adding $z_0-x\in(7/16)G$ gives $z_t\in K+(15/16)G\subset K+G$. This gives a segment of representatives of length $\norm{v'}/4\ge(R-1)/4$. At most $26^d\#X$ such sets cover $E_R$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cover}]
Fix $R$ with $E_R\ne\varnothing$. Let $M\le(CR^2)^d$ be the number of sets in the covering of $E_R$ given by Lemma~\ref{lem:group}. Since $1+(R-1)/4\ge R/4$, Lemma~\ref{lem:hit} gives a translate of $\beta K$ covering at least a proportion $p=cR/D$ of the sets in any nonempty subfamily, for some absolute $c>0$.

Choose such a translate and discard the sets it covers. Repeating this procedure leaves at most $M(1-p)^k\le Me^{-kp}$ sets after $k$ steps. Taking $k=\lfloor(\log M)/p\rfloor+1$ gives
\[
 N(E_R,\beta K)\le\frac{1+\log M}{p}\ll dD\,\frac{1+\log R}{R}.
\]
Since $r(x)\ge1$ for every $x\in K$, the sets $E_{2^j}$ with $j\ge0$ cover $K$. Summing gives
\[
 N(K,\beta K)\ll dD\sum_{j\ge0}\frac{1+j}{2^j}\ll d\left(1+\frac1b\right)^d.\qedhere
\]
\end{proof}

\begin{samepage}
\begin{remark}
Upon prompting, GPT Astra claims that $I_d\le d\,2^d\exp(-c\sqrt{\log_2^*d})$ for some absolute $c>0$ and all sufficiently large $d$, where $\log_2^*d$ is the number of iterations of $\log_2$ needed to reach at most one. The proposed argument groups points that are difficult to cover into small boxes and considers independent random shifts at several scales. If too many scales fail at a given point, one can recover information about many of the shifts from the displaced point. The volume of a common enlargement of $K$ bounds the amount of information one can recover in this way. The argument is quite technical and so we have chosen to omit it here.
\end{remark}
\end{samepage}

\pdfbookmark[1]{References}{bibliography}

\end{document}